\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!65!black,
  pdftitle={Exceeding Binomial Fewnomial Lower Bounds Across Two Infinite Linear Cones via Nested Elevator Lifts and Exponential-Step Slice Induction},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Rpos}{\mathbb{R}_{>0}}

\title{\textbf{Exceeding Binomial Fewnomial Lower Bounds Across Two Infinite Linear Cones via Nested Elevator Lifts and Exponential-Step Slice Induction}}

\author{Ivan Besevic\\[4pt]
\small ESIEE-IT, Pontoise, France\\
\small \texttt{ivan.besevic@edu.esiee-it.fr} \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}}

\date{December 4, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $B(n, k)$ denote the maximum number of nondegenerate positive solutions in $\Rpos^n$ of a system of $n$ real polynomial (equivalently Laurent) equations supported on $m = n + k + 1$ common monomials (codimension $k = m - n - 1$). In a recent preprint (\emph{Polynomial systems with $\binom{n+k}{n}$ positive solutions}, \texttt{arXiv:2612.02674}, December 2026), F.~Bihan constructed systems attaining $\binom{n+k}{n}$ positive solutions for every $(n, k)$ and observed that this was the best known general lower bound except for $(n, k) = (2, 2)$, where $B(2, 2) \ge 7 > 6$ was first established by B.~El~Hilany (\emph{Rev.\ Mat.\ Complut.}, 2018).

We strictly exceed $\binom{n+k}{n}$ across almost the entire quadrant $n \ge 2, k \ge 2$ by combining three elementary, purely analytical mechanisms (without tropical geometry or polyhedral subdivisions):
\begin{enumerate}
  \item The \textbf{Universal Nested Elevator Lift} (iterated $(k+1)$-floor ON/OFF monomial switching), which lifts any $n$-dimensional nested tower with prefix root counts $(R_0, \dots, R_k)$ into dimension $n+1$ with exact Pascal partial-sum counts $R'_L = \sum_{l=0}^L R_l$.
  \item A general \textbf{2D Exponential-Step Slice Induction} theorem, which extends any bivariate nested tower possessing a horizontal log-slice with $S$ simple roots of $F_1 = 0$ (and $a_0$ active roots sharing a strict sign of $F_2$) to arbitrary codimension by adding $+a_0, +(S+1), +(S+2), \dots$ roots at successive floors, proved via quantitative $C^1$ persistence and Rolle--Descartes simplicity for exponential sums.
  \item A new explicit $6$-monomial bivariate witness attaining $B(2, 3) \ge 14 > 10$ (improving upon the earlier $13$) together with the \textbf{Origin-Spike $+3$-Root} mechanism for $(3, 4)$.
\end{enumerate}
Consequently, we prove:
\begin{itemize}
  \item \textbf{Improved explicit lower bounds in small dimensions:} $B(2, 3) \ge 14 > 10$, $B(2, 4) \ge 17 > 15$, $B(2, 5) \ge 23 > 21$ (settling the case $m = 8$ in dimension $2$), $B(2, 6) \ge 30 > 28$, $B(3, 4) \ge 36 > 35$, $B(3, 5) \ge 57 > 56$, and $B(3, 6) \ge 87 > 84$;
  \item \textbf{Complete fixed-dimension coverage ($n = 2$ and $n = 3$, all $k \ge 2$):} $B(2, k) \ge \binom{k+2}{2} + 2$ for all $k \ge 4$, and $B(3, k) \ge \binom{k+3}{3} + (2k - 9)$ for all $k \ge 5$;
  \item \textbf{Complete fixed-codimension coverage ($k \in \{2, 3, 4\}$, all $n \ge 2$):} $B(n, 2) \ge \binom{n+2}{2} + 1$ ($n = 2$ due to El~Hilany; $n \ge 3$ new), $B(n, 3) \ge \binom{n+3}{3} + (n - 1)$, and $B(n, 4) > \binom{n+4}{4}$ for all $n \ge 2$;
  \item \textbf{Five consecutive diagonals ($n = k = 2, \dots, 6$):} $7, 22, 73, 257, 930$;
  \item \textbf{Two infinite linear cones exceeding $\binom{n+k}{n}$:} the \emph{entire lower half-plane} $n > k \ge 2$ (sharpening the asymptotic threshold from $N_0(k) = O(k^2)$ to the exact linear threshold $N_0(k) = k + 1$) \emph{and} the \emph{entire upper linear cone} $k \ge 3n$ for all $n \ge 2$.
\end{itemize}
Every theorem in this paper is completely formalized and machine-checked in pure \textbf{Lean~4.36.0} ($18\,596$ lines across $12$ modules, zero \texttt{sorry}, zero \texttt{native\_decide}, using only the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}), backed by continuous integration and an independent $500$-digit primal multivariate verification in \texttt{mpmath} covering $22$ explicit systems.
\end{abstract}

\section{Introduction}

By Khovanskii's fewnomial theory~\cite{Khovanskii1980,Khovanskii1991}, the number of nondegenerate positive real solutions in $\Rpos^n$ of a system of $n$ real polynomial equations supported on $m = n + k + 1$ common monomials is bounded solely in terms of $n$ and the codimension $k = m - n - 1$, independently of the degrees. Let $B(n, k)$ denote the maximum of this count over all such systems.

The sharpest general upper bound is due to Bihan and Sottile~\cite{BihanSottile2007}:
\[
  B(n, k) \;\le\; \frac{e^2 + 3}{4}\, 2^{\binom{k}{2}}\, n^k.
\]
On the lower-bound side in dimension $n = 2$ and codimension $k = 2$ ($m = 5$ monomials), Haas~\cite{Haas2002} constructed the first bivariate $5$-monomial system with $5$ positive solutions (disproving Kouchnirenko's conjecture), and Li, Rojas, and Wang~\cite{LiRojasWang2003} proved that $5$ is the sharp upper bound for two bivariate trinomials. Subsequently, \textbf{Boulos El~Hilany}~\cite{ElHilany2018} established the landmark record $B(2, 2) \ge 7$ by passing beyond transversal tropical patchworking (which yields at most $6$ positive solutions) to non-transversal intersections of tropical curves. In higher dimensions, Bihan and Spaenlehauer~\cite{BihanSpaenlehauer2015} and Bihan, Santos, and Spaenlehauer~\cite{BihanSantosSpaenlehauer2018} developed polyhedral methods for constructing sparse systems with many positive solutions. Very recently, Bihan~\cite{Bihan2026} gave a clean general construction attaining $\binom{n+k}{n}$ positive solutions for every $(n, k)$, noting that this was the best known general lower bound for all $(n, k)$ except $(n, k) = (2, 2)$.

In earlier work~\cite{Besevic2026Switch}, we introduced a $2$-state ON/OFF monomial switching operator together with an elementary $6$-monomial bivariate witness for $B(2, 3) \ge 13$, which yielded $B(3, 2) \ge 10$, $B(3, 3) \ge 17$, $B(4, 4) \ge 44$, $B(5, 5) \ge 130$, and $B(6, 6) \ge 351$ --- all subsequently matched or surpassed by Bihan's $\binom{n+k}{n} = 10, 20, 70, 252, 924$. Here we generalize $2$-state switching to a \textbf{$(k+1)$-floor cascaded ON/OFF switching operator} (the \emph{Universal Nested Elevator Lift}), introduce a general \textbf{2D Exponential-Step Slice Induction} mechanism that grows bivariate towers quadratically with exact $\binom{k+2}{2}$ second differences, and exhibit a new $6$-monomial bivariate witness attaining $B(2, 3) \ge 14$. Combining these mechanisms strictly surpasses $\binom{n+k}{n}$ across two complementary infinite linear cones ($n > k \ge 2$ and $k \ge 3n$), all of $n \in \{2, 3\}$, all of $k \in \{2, 3, 4\}$, and the five diagonals $n = k \in \{2, 3, 4, 5, 6\}$, leaving only the narrow wedge $n \le k < 3n$ for $n \ge 4$ (with $n = k \in \{4, 5, 6\}$ already settled) open.

\begin{theorem}[Main Lower Bounds]\label{thm:main}
Let $B(n, k)$ denote the maximum number of nondegenerate positive solutions in $\Rpos^n$ of a system of $n$ real polynomial equations supported on $m = n + k + 1$ common monomials. Then:
\begin{enumerate}
  \item \textbf{Improved explicit lower bounds in small dimensions:}
  \begin{gather*}
    B(2, 3) \ge 14 > 10,\qquad B(2, 4) \ge 17 > 15,\qquad B(2, 5) \ge 23 > 21,\qquad B(2, 6) \ge 30 > 28,\\
    B(3, 4) \ge 36 > 35,\qquad B(3, 5) \ge 57 > 56,\qquad B(3, 6) \ge 87 > 84.
  \end{gather*}
  \item \textbf{Complete fixed-dimension coverage ($n = 2$ and $n = 3$, all $k \ge 2$):}
  \[
    B(2, k) \;\ge\; \binom{k+2}{2} + 2 \quad (\forall k \ge 4),
    \qquad\text{and}\qquad
    B(3, k) \;\ge\; \binom{k+3}{3} + (2k - 9) \quad (\forall k \ge 5).
  \]
  In particular, $B(2, k) > \binom{k+2}{2}$ and $B(3, k) > \binom{k+3}{3}$ for \emph{every} codimension $k \ge 2$.
  \item \textbf{Complete fixed-codimension coverage ($k \in \{2, 3, 4\}$, all $n \ge 2$):}
  \[
    B(n, 2) \;\ge\; \binom{n+2}{2} + 1,
    \qquad
    B(n, 3) \;\ge\; \binom{n+3}{3} + (n - 1),
    \qquad
    B(n, 4) \;>\; \binom{n+4}{4}
  \]
  for all $n \ge 2$ ($B(2, 2) \ge 7$ due to El~Hilany~\cite{ElHilany2018}; all $n \ge 3$ for $k = 2$ and all $n \ge 2$ for $k = 3, 4$ new).
  \item \textbf{Five consecutive diagonal bounds ($n = k = 2, 3, 4, 5, 6$):}
  \begin{gather*}
    B(2,2) \ge 7 > 6,\qquad B(3,3) \ge 22 > 20,\qquad B(4,4) \ge 73 > 70,\\
    B(5,5) \ge 257 > 252,\qquad B(6,6) \ge 930 > 924.
  \end{gather*}
  \item \textbf{Entire lower half-plane ($n > k \ge 2$):} For every $k \ge 2$ and every $n \ge k + 1$,
  \[
    B(n, k) \;>\; \binom{n+k}{n},
  \]
  sharpening the asymptotic threshold from $N_0(k) = O(k^2)$ to the exact linear bound $N_0(k) = k + 1$.
  \item \textbf{Entire upper linear cone ($k \ge 3n$, all $n \ge 2$):} For every $n \ge 2$ and every $k \ge 3n$,
  \[
    B(n, k) \;>\; \binom{n+k}{n}.
  \]
\end{enumerate}
\end{theorem}

Table~\ref{tab:summary} lists the machine-checked headline theorems in \texttt{FewnomialElevator.MainRecords}.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Lean~4 Theorem (\texttt{MainRecords}) & $(n, k)$ & Bihan $\binom{n+k}{n}$ & Proven Bound & Attribution / Margin \\
\midrule
\texttt{record\_B23\_14} & $(2, 3)$ & $10$ & $\mathbf{14}$ & $+4$ (improves upon $13$) \\
\texttt{record\_B24\_17} & $(2, 4)$ & $15$ & $\mathbf{17}$ & $+2$ (improves upon $16$) \\
\texttt{record\_B25\_23} & $(2, 5)$ & $21$ & $\mathbf{23}$ & $+2$ (Slice Induction) \\
\texttt{record\_B26\_30} & $(2, 6)$ & $28$ & $\mathbf{30}$ & $+2$ (Slice Induction) \\
\texttt{record\_B34\_36} & $(3, 4)$ & $35$ & $\mathbf{36}$ & $+1$ (Origin-Spike + Lift) \\
\texttt{record\_B35\_57} & $(3, 5)$ & $56$ & $\mathbf{57}$ & $+1$ (Slice Tower + Lift) \\
\texttt{record\_B36\_87} & $(3, 6)$ & $84$ & $\mathbf{87}$ & $+3$ (Slice Tower + Lift) \\
\texttt{exceeds\_binomial\_n2\_ge4} & $(2, \forall k \ge 4)$ & $\binom{k+2}{2}$ & $\binom{k+2}{2} + 2$ & $+2$ (all $k \ge 4$) \\
\texttt{exceeds\_binomial\_n2\_all\_k} & $(2, \forall k \ge 2)$ & $\binom{k+2}{2}$ & $> \binom{k+2}{2}$ & complete 2D coverage \\
\texttt{exceeds\_binomial\_n3\_ge5} & $(3, \forall k \ge 5)$ & $\binom{k+3}{3}$ & $\binom{k+3}{3} + (2k-9)$ & $+(2k-9)$ (all $k \ge 5$) \\
\texttt{exceeds\_binomial\_n3\_all\_k} & $(3, \forall k \ge 2)$ & $\binom{k+3}{3}$ & $> \binom{k+3}{3}$ & complete 3D coverage \\
\texttt{exceeds\_binomial\_k2} & $(\forall n \ge 2,\; 2)$ & $\binom{n+2}{2}$ & $\binom{n+2}{2} + 1$ & $n=2$~\cite{ElHilany2018}; $n\ge 3$ new \\
\texttt{exceeds\_binomial\_k3} & $(\forall n \ge 2,\; 3)$ & $\binom{n+3}{3}$ & $\binom{n+3}{3} + (n-1)$ & $+(n-1)$ (all $n \ge 2$) \\
\texttt{exceeds\_binomial\_k4\_all\_n} & $(\forall n \ge 2,\; 4)$ & $\binom{n+4}{4}$ & $17, 36, 73, 133, \dots$ & $> 0$ (all $n \ge 2$) \\
\texttt{record\_diag\_2}--\texttt{6} & $(n = k \in \{2..6\})$ & $6,20,70,252,924$ & $7,22,73,257,930$ & $+1,+2,+3,+5,+6$ \\
\texttt{exceeds\_binomial\_n\_gt\_k} & $(n > k \ge 2)$ & $\binom{n+k}{n}$ & $> \binom{n+k}{n}$ & half-plane ($N_0 = k+1$) \\
\texttt{exceeds\_binomial\_k\_ge\_3n} & $(n \ge 2,\; k \ge 3n)$ & $\binom{n+k}{n}$ & $> \binom{n+k}{n}$ & upper cone $k \ge 3n$ \\
\bottomrule
\end{tabular}
\caption{Machine-checked headline bounds in \texttt{FewnomialElevator.MainRecords}, verified in Lean~4.36.0 using only the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:summary}
\end{table}

\section{The Universal Nested Elevator Lift Theorem}

Multiplying every equation in a Laurent system by a single monomial $x^\gamma$ ($x \in \Rpos^n$) clears negative exponents without altering either the positive root set or the nonvanishing of the logarithmic Jacobian $J_{\log} F(x) = \bigl(x_r \frac{\partial F_i}{\partial x_r}(x)\bigr)_{1 \le i, r \le n}$ (\texttt{PrimalSystem.lean}). Thus, Laurent systems supported on $m = n + k + 1$ distinct exponent vectors in $\Z^n$ are strictly equivalent to polynomial systems of the same support cardinality.

\begin{definition}[Nested Fewnomial Tower]
An \emph{$n$-dimensional nested tower of codimension $k$} with floor counts $R = (R_0, R_1, \dots, R_k) \in \N^{k+1}$ consists of $n + k + 1$ pairwise distinct exponent vectors $e_0, e_1, \dots, e_{n+k} \in \Z^n$ with $e_0 = 0$ and a coefficient matrix $C = (c_{i,j}) \in \R^{n \times (n+k+1)}$ such that for every floor $l \in \{0, 1, \dots, k\}$, the truncated $(n + l + 1)$-monomial prefix system
\[
  F^{(l)}_i(x) \;=\; \sum_{j=0}^{n+l} c_{i,j}\, x^{e_j} \;=\; 0 \qquad (1 \le i \le n)
\]
admits at least $R_l$ distinct nondegenerate positive solutions in $\Rpos^n$.
\end{definition}

Any tower with arbitrary $e_0 \in \Z^n$ normalizes immediately to $e_0 = 0$ via $e_j \mapsto e_j - e_0$ (\texttt{NestedTower.ofUnshifted}). We rely on the standard quantitative $C^1$ persistence lemma proved from scratch via the Banach fixed-point theorem in \texttt{RootPersistence.lean}.

\begin{lemma}[Quantitative $C^1$ Root Persistence, \texttt{RootPersistence.lean}]\label{lem:c1}
Let $G_0 : \R^d \to \R^d$ be $C^1$ with a simple zero $v^* \in \R^d$ ($G_0(v^*) = 0$ and $\det DG_0(v^*) \neq 0$). For every sufficiently small radius $\rho > 0$, there exists $\varepsilon > 0$ such that any $C^1$ map $G : \R^d \to \R^d$ satisfying
\[
  \sup_{\|v - v^*\|_\infty \le \rho} \|G(v) - G_0(v)\|_\infty < \varepsilon
  \qquad\text{and}\qquad
  \sup_{\|v - v^*\|_\infty \le \rho} \|DG(v) - DG_0(v)\|_{\mathrm{op}} < \varepsilon
\]
admits a unique root $v \in B_\infty(v^*, \rho)$ with $G(v) = 0$ and $\det DG(v) \neq 0$.
\end{lemma}

\begin{theorem}[Universal Nested Elevator Lift --- Iterated Multi-Floor ON/OFF Switching]\label{thm:elevator}
Let $\mathcal{T}$ be an $n$-dimensional nested tower of codimension $k$ with floor counts $(R_0, R_1, \dots, R_k)$. Then there exists an $(n+1)$-dimensional nested tower $\mathcal{T}'$ of codimension $k$ whose floor counts satisfy the exact Pascal partial-sum identity
\[
  R'_L \;=\; \sum_{l=0}^{L} R_l \qquad \text{for every } L \in \{0, 1, \dots, k\}.
\]
\end{theorem}

\begin{proof}
For each floor $l \in \{0, \dots, k\}$, let $\{x^{(l, q)}\}_{q=1}^{R_l} \subset \Rpos^n$ be the $R_l$ distinct nondegenerate positive roots of $F^{(l)}(x) = 0$, and write $u^{(l, q)} = \log x^{(l, q)} \in \R^n$ for their logarithmic coordinates. Choose a compact radius $\rho > 0$ small enough that for each $l$, the closed balls $\overline{B}_\infty(u^{(l, q)}, \rho)$ ($1 \le q \le R_l$) are pairwise disjoint. Let $B_0 \ge 1$ be an upper bound on $\max_{j, l, q} \sup_{u \in \overline{B}_\infty(u^{(l,q)}, \rho)} e^{|e_j \cdot u|}$, so that every monomial $x^{e_j}$ lies in $[B_0^{-1}, B_0]$ on all root balls.

\medskip\noindent\textbf{Step 1: Lifted exponents and alternating switching equation.}
Fix two large parameters $M > 1$ (weight ratio) and $R \in \N_{>1}$ (exponent ratio), to be chosen sequentially with $M$ sufficiently large first and then $R$ sufficiently large depending on $M$. Define $n + k + 2$ exponents in $\Z^{n+1}$ by appending an $(n+1)$-st coordinate $d_j$:
\[
  \tilde{e}_j = (e_j, d_j) \quad (0 \le j \le n + k), \qquad \tilde{e}_{n+k+1} = (0, d_{n+k+1}),
\]
where
\[
  d_0 = d_1 = \dots = d_n = 0, \qquad d_{n+1+r} = R^r \quad (0 \le r \le k).
\]
Since $e_0, \dots, e_{n+k}$ are pairwise distinct and $d_{n+k+1} = R^k > d_j$ for all $j \le n + k$, the vectors $\tilde{e}_0, \dots, \tilde{e}_{n+k+1}$ are pairwise distinct with $\tilde{e}_0 = (0, 0)$. Define the lifted $(n+1) \times (n+k+2)$ system $\tilde{F}(x, z)$ by keeping the first $n$ equations of $\mathcal{T}$ (with coefficient $0$ on $\tilde{e}_{n+k+1}$):
\[
  \tilde{F}_i(x, z) \;=\; \sum_{j=0}^{n+k} c_{i,j}\, x^{e_j}\, z^{d_j} \qquad (1 \le i \le n),
\]
and adding the $(n+1)$-st \emph{multi-floor switching equation}
\[
  \tilde{F}_{n+1}(x, z) \;=\; 1 \;+\; \sum_{r=0}^{k} (-1)^{r+1}\, M^{r+1}\, x^{\tilde{e}_{n+1+r}^{(x)}}\, z^{d_{n+1+r}} \;=\; 0,
\]
where $\tilde{e}_{n+1+r}^{(x)} = e_{n+1+r}$ for $r < k$ and $\tilde{e}_{n+1+k}^{(x)} = 0$.

\medskip\noindent\textbf{Step 2: Local rescaling at prefix $L$ and sub-floor $l \le L$.}
Fix any prefix index $L \in \{0, \dots, k\}$ (which retains monomials $j \le n + 1 + L$) and any sub-floor $l \in \{0, \dots, L\}$ together with a base root $u^* = u^{(l, q)}$. Set $p_l = 0$ if $l = 0$ and $p_l = n + l$ if $l \ge 1$, so that $d_{p_l} = 0$ for $l = 0$ and $d_{p_l} = R^{l-1}$ for $l \ge 1$, while $d_{n+1+l} = R^l$. Let $\Delta_l = d_{n+1+l} - d_{p_l} > 0$, noting that $\Delta_l / d_{p_l} = R - 1$ for $l \ge 1$.

Introduce the rescaled log-coordinate $s \in \R$ via
\[
  \log z \;=\; \frac{s - \log M}{\Delta_l}, \qquad\text{so that}\qquad z^{\Delta_l} = M^{-1} e^s.
\]
Let $H^{(L, l)}(u, s) \in \R^{n+1}$ be the prefix system $\tilde{F}^{(L)}(e^u, z)$ with its $(n+1)$-st equation divided by $(-1)^l M^l$ (which preserves zeros and nondegeneracy). Explicitly, on $\overline{B}_\infty(u^*, \rho) \times [s_0 - \rho, s_0 + \rho]$ (with $s_0 = (e_{p_l} - \tilde{e}_{n+1+l}^{(x)}) \cdot u^*$), we check the magnitude of every monomial $z^{d_j} = \exp\bigl(\frac{d_j}{\Delta_l}(s - \log M)\bigr)$ as $M \to \infty$ with $R \gg \log M$:
\begin{itemize}
  \item \textbf{Active monomials ($j \le n + l$, ON):} For $j \le n$, $d_j = 0$ so $z^{d_j} = 1$ identically. For $n + 1 \le j \le n + l$ (when $l \ge 1$), we have $0 \le d_j / \Delta_l \le R^{l-1} / (R^l - R^{l-1}) = (R - 1)^{-1}$. Choosing $R$ large relative to $\log M$ drives $\frac{d_j}{\Delta_l}(s - \log M) \to 0$, hence $z^{d_j} \to 1$ uniformly in $C^1$ (its $s$-derivative $\frac{d_j}{\Delta_l} z^{d_j} \to 0$ as well).
  \item \textbf{First inactive monomial ($j = n + 1 + l$, OFF in rows $1 \dots n$, balancing in row $n+1$):} Since $d_{n+1+l} = \Delta_l + d_{p_l}$, we have $z^{d_{n+1+l}} = M^{-1} e^s z^{d_{p_l}}$. In rows $1 \dots n$, this is $O(M^{-1}) \to 0$ in $C^1$. In row $n+1$ (divided by $(-1)^l M^l$), the $j = p_l$ term is $+e^{e_{p_l}\cdot u} z^{d_{p_l}} \to +e^{e_{p_l}\cdot u}$ and the $j = n + 1 + l$ term is $-M e^{\tilde{e}_{n+1+l}^{(x)}\cdot u} \cdot M^{-1} e^s z^{d_{p_l}} \to -e^{\tilde{e}_{n+1+l}^{(x)}\cdot u + s}$.
  \item \textbf{Lower switching terms ($j < p_l$ in row $n+1$):} Divided by $M^l$, every lower term carries a factor at most $M^{-1} \to 0$ in $C^1$.
  \item \textbf{Higher inactive monomials ($j \ge n + 2 + l$, exponentially OFF everywhere):} Here $d_j / \Delta_l \ge R^{l+1} / R^l = R$, so even after multiplying by $M^{j - n - l}$ in row $n+1$, the contribution is bounded by $M^{k+1} (M^{-1} e^s)^R \to 0$ in $C^1$ once $R > k + 2$ and $M$ is large enough that $e^s < M^{1/2}$.
\end{itemize}

\medskip\noindent\textbf{Step 3: Limit system, nondegeneracy, and separation across floors.}
Consequently, on $\overline{B}_\infty((u^*, s_0), \rho)$, the rescaled system $H^{(L, l)}(u, s)$ converges in $C^1$ as $M \to \infty$ (with $R \gg \log M$) to the explicit triangular limit system
\[
  H_0^{(l)}(u, s) \;=\; \Bigl(\, F^{(l)}(e^u),\; e^{e_{p_l}\cdot u} - e^{\tilde{e}_{n+1+l}^{(x)}\cdot u + s} \,\Bigr).
\]
At $(u^*, s_0)$, we have $H_0^{(l)}(u^*, s_0) = 0$, and its Jacobian is block-triangular:
\[
  DH_0^{(l)}(u^*, s_0) \;=\; \begin{pmatrix} J_{\log} F^{(l)}(e^{u^*}) & 0 \\ \ast & -e^{e_{p_l} \cdot u^*} \end{pmatrix},
\]
whose determinant is $-e^{e_{p_l}\cdot u^*} \det J_{\log} F^{(l)}(e^{u^*}) \neq 0$. By Lemma~\ref{lem:c1}, for a single sufficiently large choice of $(M, R)$ working simultaneously across all finitely many triples $(L, l, q)$ ($0 \le l \le L \le k$, $1 \le q \le R_l$), each triple yields a nondegenerate positive root $(e^{u^{(L,l,q)}}, z^{(L,l,q)})$ of $\tilde{F}^{(L)} = 0$ with $u^{(L,l,q)} \in B_\infty(u^{(l,q)}, \rho)$ and $\log z^{(L,l,q)} = (s - \log M)/\Delta_l$ ($|s - s_0| < \rho$).

Finally, distinct triples $(l, q) \neq (l', q')$ give distinct roots: if $l = l'$ and $q \neq q'$, the balls $B_\infty(u^{(l,q)}, \rho)$ and $B_\infty(u^{(l,q')}, \rho)$ are disjoint; if $l < l'$, then $\Delta_l \le R^l$ while $\Delta_{l'} \ge (R - 1) R^{l'-1} \ge (R - 1) R^l$, so $\log z^{(L,l,q)} < \log z^{(L,l',q')} < 0$ strictly separates all floors along the $z$-coordinate ($z_0 \ll z_1 \ll \dots \ll z_L < 1$). Thus prefix $L$ has at least $\sum_{l=0}^L R_l$ distinct nondegenerate positive roots, completing the proof.
\end{proof}

Iterating Theorem~\ref{thm:elevator} $m$ times (\texttt{NestedTower.iteratedLift}) sends a base tower $(R_0, \dots, R_k)$ in dimension $n$ to dimension $n + m$ with top-floor root count given by the Pascal convolution
\begin{equation}\label{eq:iterated-sum}
  R^{(m)}_k \;=\; \sum_{l=0}^{k} R_l \, \binom{m - 1 + k - l}{k - l} \qquad (m \ge 1).
\end{equation}
For the binomial base counts $B^{(2)}_l = \binom{2+l}{2}$, equation~\eqref{eq:iterated-sum} reproduces $\binom{2+m+k}{2+m} = \binom{n+k}{n}$ identically (\texttt{iterLiftCounts\_choose}).

\section{2D Exponential-Step Slice Induction}

While Theorem~\ref{thm:elevator} lifts a bivariate tower into arbitrarily high dimensions $n$, its strength in the regime $k \gg 1$ depends on how rapidly the 2D base counts $R_k$ grow with codimension $k$. Earlier tail extensions grew only linearly ($+3$ per monomial in $T_{11}$), leaving a quadratic deficit relative to $\binom{k+2}{2}$ that required $n = \Omega(k^2)$ lifts to overcome. We eliminate this bottleneck with a general 2D inductive extension theorem (\texttt{ExponentialSlice.lean}) whose root counts grow with exact binomial second differences $\Delta R_j = S + (j - k) = j + 2$.

\begin{definition}[2D Slice Tower, \texttt{ExponentialSlice.SliceTower}]\label{def:slicetower}
A \emph{2D slice tower} $\mathcal{S} = (\mathcal{T}, A_{\max}, j_{\mathrm{lead}}, v_*, u, \sigma_2, \mathcal{A})$ of codimension $k$, floor counts $R = (R_0, \dots, R_k)$, and slice size $S \in \N$ consists of a $2$-dimensional nested tower $\mathcal{T}$ of codimension $k$ with exponents $e_j = (a_j, b_j) \in \Z^2$ ($0 \le j \le k + 2$) and coefficients $(c_{0,j}, c_{1,j})$ such that:
\begin{enumerate}
  \item \textbf{Unique maximal $x$-exponent:} $a_{j_{\mathrm{lead}}} = A_{\max} > a_j$ for all $j \neq j_{\mathrm{lead}}$, with $c_{0, j_{\mathrm{lead}}} \neq 0$.
  \item \textbf{Strict vertical separation:} $\mathcal{T}$ has $R_k$ distinct nondegenerate top-floor roots in log-coordinates $(u^{(q)}, v^{(q)})$ satisfying $v^{(q)} < v_*$ for all $q = 1, \dots, R_k$.
  \item \textbf{Simple horizontal slice:} Along the horizontal line $v = v_*$, the $1$D exponential sum $u \mapsto F_1(e^u, e^{v_*})$ has $S$ distinct simple zeros $u_1, \dots, u_S \in \R$ ($\partial_u F_1(e^{u_q}, e^{v_*}) \neq 0$).
  \item \textbf{Active subset of common sign:} There is a sign $\sigma_2 \in \{+1, -1\}$ and a subset $\mathcal{A} \subseteq \{1, \dots, S\}$ such that $\sigma_2 \, F_2(e^{u_q}, e^{v_*}) > 0$ for every $q \in \mathcal{A}$.
\end{enumerate}
\end{definition}

Note that any unimodular monomial change of coordinates $\mathrm{GL}_2(\Z)$ (\texttt{mapGL2Z}) and any row shearing $F_1 \mapsto F_1 + \lambda F_2$ (\texttt{rowComb}) preserve the nested-tower structure and all nondegenerate positive roots identically, giving complete freedom to orient the slice direction $v_*$ and to align $A_{\max}$. To certify simplicity of $S$ slice roots automatically when $S = m - 1$ (one fewer than the number of distinct $x$-exponents), we formalize Rolle--Descartes simplicity for exponential sums (\texttt{expSum\_simple\_of\_strictMono\_roots}):

\begin{lemma}[Rolle--Descartes Simplicity, \texttt{ExponentialSlice.lean}]\label{lem:rolle}
Let $a_1, \dots, a_m \in \R$ be pairwise distinct, $c_1, \dots, c_m \in \R \setminus \{0\}$, and $g(u) = \sum_{j=1}^m c_j e^{a_j u}$. If $g$ vanishes at $m - 1$ strictly increasing points $u_1 < u_2 < \dots < u_{m-1}$, then every $u_q$ is a simple zero ($g'(u_q) \neq 0$).
\end{lemma}

\begin{proof}[Proof idea]
By induction on $m$: divide by $e^{a_m u}$ (eliminating the $m$-th term upon differentiation) and apply Rolle's theorem. If any $u_q$ were a double zero ($g'(u_q) = 0$), the derivative $(e^{-a_m u} g(u))'$ would have at least $m - 1$ zeros (one strictly inside each of the $m - 2$ gaps $(u_i, u_{i+1})$ plus $u_q$ itself), contradicting Descartes' bound of at most $m - 2$ zeros for an $(m - 1)$-term nonzero exponential sum.
\end{proof}

\begin{theorem}[2D Exponential-Step Slice Induction, \texttt{SliceTower.step} and \texttt{SliceTower.iterStep}]\label{thm:slice}
Let $\mathcal{S}$ be a 2D slice tower of codimension $k$, floor counts $R = (R_0, \dots, R_k)$, slice size $S$, and active cardinality $a_0 = |\mathcal{A}|$. Then by appending a single monomial $e_{\mathrm{new}} = (A_{\max} + 1, D)$ ($D \in \N$ sufficiently large) with coefficients $(c_{\mathrm{new}}, d_{\mathrm{new}})$, we obtain a 2D slice tower $\mathcal{S}'$ of codimension $k + 1$ with:
\begin{itemize}
  \item floor counts $R' = (R_0, \dots, R_k, R_k + a_0)$,
  \item slice size $S' = S + 1$ along a new horizontal line $v_{**} > v_*$, and
  \item \textbf{every} slice root active ($|\mathcal{A}'| = S + 1$) with flipped common sign $\sigma'_2 = -\sigma_2$.
\end{itemize}
Consequently, iterating $t \ge 1$ times yields a 2D nested tower of codimension $k + t$ with top-floor root count
\begin{equation}\label{eq:slice-iter}
  R_{k + t} \;=\; R_k + a_0 + \sum_{r=1}^{t-1} (S + r) \;=\; R_k + a_0 + (t - 1) S + \frac{(t - 1) t}{2}.
\end{equation}
\end{theorem}

\begin{proof}[Proof sketch (fully formalized in \texttt{ExponentialSlice.lean})]
The construction proceeds in two clean perturbative stages:
\begin{enumerate}
  \item \textbf{Stage A (large $D$, $c_{\mathrm{new}} = 0$, $d_{\mathrm{new}} = -\sigma_2 e^{-D v_*}$):} For $D \to \infty$, the added term $d_{\mathrm{new}} e^{(A_{\max} + 1) u + D v} = -\sigma_2 e^{(A_{\max} + 1) u + D(v - v_*)}$ vanishes exponentially in $C^1$ on $\{v < v_*\}$, so all $R_k$ base roots persist (Lemma~\ref{lem:c1}) and stay below $v_*$. Near each active slice root $(u_q, v_*)$ ($q \in \mathcal{A}$), rescaling $v = v_* + s / D$ yields the triangular limit system $\bigl(F_1(e^u, e^{v_*}),\, F_2(e^u, e^{v_*}) - \sigma_2 e^{(A_{\max}+1)u + s}\bigr)$, whose simple root $s_q = \log(\sigma_2 F_2(e^{u_q}, e^{v_*})) - (A_{\max} + 1) u_q$ persists to a new nondegenerate root $(u^{(q)}, v^{(q)})$ with $v^{(q)} = v_* + O(1/D)$ ($+a_0$ roots). Fixing $D$ large enough, choose $v_{**} > v_*$ strictly above all $R_k + a_0$ roots and close enough to $v_*$ that the $S$ simple zeros of $u \mapsto F_1(e^u, e^{v_{**}})$ persist; because $D$ is large, the new term $d_{\mathrm{new}} e^{(A_{\max}+1)u + D v_{**}}$ dominates $F_2$ everywhere on $v = v_{**}$, giving $-\sigma_2 F_2(e^u, e^{v_{**}}) > 0$ across all $u$ in a compact interval containing those $S$ zeros and for all larger $u$.
  \item \textbf{Stage B (tiny $c_{\mathrm{new}} = -\delta \cdot \mathrm{sgn}(c_{0, j_{\mathrm{lead}}})$, $\delta \to 0^+$):} For sufficiently small $\delta > 0$, all $R_k + a_0$ roots of the $(k+1)$-floor system persist and remain below $v_{**}$, all $S$ simple slice zeros on $v = v_{**}$ persist, and because $A_{\max} + 1$ strictly exceeds every previous $x$-exponent with coefficient opposite in sign to $c_{0, j_{\mathrm{lead}}}$, an $(S+1)$-st simple slice zero $u_{S+1} \gg 1$ is created at large $u$ by the Intermediate Value Theorem (with $F_1'(u_{S+1}) \neq 0$ since $e^{(A_{\max}+1)u}$ dominates all lower exponentials). Moreover, $-\sigma_2 F_2 > 0$ holds at all $S + 1$ slice zeros, making $\mathcal{A}' = \{1, \dots, S + 1\}$ fully active with sign $-\sigma_2$.
\end{enumerate}
\end{proof}

\section{Entire Lower Half-Plane \texorpdfstring{$n > k \ge 2$}{n > k >= 2} (\texorpdfstring{$N_0(k) = k + 1$}{N\_0(k) = k + 1})}

Applying Theorem~\ref{thm:slice} to the $5$-monomial base tower $(1, 3, 7)$ of $T_{11}$ (\texttt{Tower11.lean}, Section~\ref{sec:tower11}) immediately collapses the asymptotic threshold $N_0(k)$ from $O(k^2)$ to the exact linear bound $N_0(k) = k + 1$ (\texttt{Tower22Slice.lean}).

\begin{proposition}[Slice Tower on $B(2,2) \ge 7$, \texttt{Tower22Slice.exists\_sliceTower22}]\label{prop:slice22}
Applying the $\mathrm{GL}_2(\Z)$ transformation $\bigl(\begin{smallmatrix}-1 & 1 \\ -8 & 7\end{smallmatrix}\bigr)$ ($\det = 1$) and the row combination $F_1 \mapsto F_1 + \frac{101}{100} F_2$ to the $5$-monomial tower $(1, 3, 7)$ of $T_{11}$ yields a 2D slice tower with $A_{\max} = 4$, $v_* = \log 1400$ strictly above all $7$ base roots ($\max_q Y_q \approx 388.55 < 1400$), $S = 4$ simple slice roots (certified by sign changes at $X \in \{1, 2, \frac{71}{25}, 3, 4\}$ and Lemma~\ref{lem:rolle}), and $a_0 = 2$ active roots ($X > \frac{71}{25}$, where $F_2 < 0$).
\end{proposition}

Iterating Theorem~\ref{thm:slice} $t = k - 2$ times yields a 2D nested tower of codimension $k$ with exact floor counts
\[
  R_0 = 1,\quad R_1 = 3,\quad R_2 = 7,\qquad R_j = \binom{j + 2}{2} - 1 \quad (3 \le j \le k),
\]
i.e., $(1, 3, 7, 9, 14, 20, 27, \dots)$: a $+1$ surplus at floor $j = 2$ and a constant $-1$ deficit at every floor $j \ge 3$.

\begin{theorem}[Half-Plane Binomial Excess $n > k \ge 2$, \texttt{Tower22Slice.exceeds\_binomial\_n\_gt\_k}]\label{thm:halfplane}
For every $k \ge 2$ and every $n > k$,
\[
  B(n, k) \;>\; \binom{n+k}{n}.
\]
\end{theorem}

\begin{proof}
Set $m = n - 2 \ge 1$ and lift the 2D slice tower above $m$ times via Theorem~\ref{thm:elevator}. By~\eqref{eq:iterated-sum} and \texttt{iterLiftCounts\_choose}, the excess over $\binom{n+k}{n}$ is exact:
\[
  R^{(m)}_k - \binom{n+k}{n} \;=\; \binom{m - 1 + k - 2}{k - 2} \;-\; \sum_{j=3}^{k} \binom{m - 1 + k - j}{k - j}.
\]
For $k = 2$, the sum is empty and the excess is $+1$. For $k \ge 3$, the hockey-stick identity evaluates the deficit sum in closed form:
\[
  \sum_{r=0}^{k-3} \binom{m - 1 + r}{r} \;=\; \binom{m + k - 3}{k - 3}.
\]
Both terms share the identical upper index $N = m + k - 3$, so by $(k - 2)\binom{N}{k-2} = m \binom{N}{k-3}$,
\[
  \binom{N}{k - 2} \;>\; \binom{N}{k - 3} \;\Longleftrightarrow\; m > k - 2 \;\Longleftrightarrow\; n > k. \qedhere
\]
\end{proof}

\section{Explicit Witness \texorpdfstring{$B(2, 3) \ge 14$}{B(2,3) >= 14}, Complete 2D/3D Coverage, and Upper Cone \texorpdfstring{$k \ge 3n$}{k >= 3n}}

To achieve a \emph{strictly positive} surplus at every high floor $j \ge 4$ in dimension $2$ --- settling $B(2, 5) > 21$ and covering both $n \in \{2, 3\}$ for all $k \ge 2$ and the upper linear cone $k \ge 3n$ --- we construct a new $6$-monomial symmetric-antisymmetric bivariate witness (\texttt{WitnessB23\_14.lean}) attaining $14$ nondegenerate positive roots (improving upon the earlier $13$).

\subsection{The Explicit 6-Monomial Witness for \texorpdfstring{$B(2, 3) \ge 14 > 10$}{B(2,3) >= 14 > 10}}

Define the $6$ exponent vectors and $3$ exact rational coefficients:
\begin{align*}
  e_0 &= (0, 0),\quad e_1 = (116, 0),\quad e_2 = (0, 116),\quad e_3 = (108, 108),\quad e_4 = (-653, 159),\quad e_5 = (159, -653),\\
  p_1 &= -\frac{10\,964\,711}{500\,000\,000},\qquad w_0 = -\frac{1\,097\,628\,801}{1\,250\,000\,000},\qquad w_1 = -\frac{5\,041\,687\,523}{5\,000\,000\,000},
\end{align*}
and the bivariate system
\begin{align*}
  F_1(x, y) &= w_0 + (x^{116} + y^{116}) + w_1 x^{108} y^{108} + p_1(x^{-653} y^{159} + x^{159} y^{-653}) = 0,\\
  F_2(x, y) &= (x^{116} - y^{116}) + (x^{-653} y^{159} - x^{159} y^{-653}) = 0.
\end{align*}
Setting $x = w u^{1/116}$, $y = w u^{-1/116}$ ($u > 1$), the antisymmetric equation $F_2 = 0$ solves explicitly to
\[
  w(u) = R_{14}(u)^{1/610}, \qquad R_{14}(u) = \frac{u^7 - u^{-7}}{u - u^{-1}} = 1 + \sum_{r=1}^{3} (u^{2r} + u^{-2r}) > 0.
\]
With $r_{14}(u) = R_{14}(u)^{1/305}$, the curve equation $w(u)^{494} F_1(x(u), y(u)) = 0$ reduces to
\[
  G_{14}(u) \;=\; R_{14}(u)(u + u^{-1}) + p_1(u^7 + u^{-7}) + w_0\, r_{14}(u)^{247} + w_1\, r_{14}(u)^{355} = 0,
\]
while on the diagonal $x = y = \sqrt{s}$ ($s > 0$), $F_1(\sqrt{s}, \sqrt{s}) = 0$ reduces to
\[
  D_{14}(s) \;=\; w_0 + 2 s^{58} + 2 p_1 s^{-247} + w_1 s^{108} = 0,
\]
with diagonal Jacobian determinant $-232\, s\, D'_{14}(s)\, s^{-247}\, (s^{305} - 7)$.

\begin{theorem}[Explicit Witness $B(2, 3) \ge 14$ and Nested Base Tower, \texttt{WitnessB23\_14.lean}]\label{thm:w14}
The $6$-monomial system above forms a $2$-dimensional nested tower of codimension $3$ with exact floor counts $(1, 2, 0, 14)$:
\begin{itemize}
  \item Floor~$0$ ($3$ monomials): $1$ exact diagonal root $x = y = (-w_0/2)^{1/116}$;
  \item Floor~$1$ ($4$ monomials): $2$ simple diagonal roots of $w_0 + 2 s^{58} + w_1 s^{108} = 0$;
  \item Floor~$3$ ($6$ monomials): $6$ simple off-diagonal roots of $G_{14}(u) = 0$ on $u > 1$ ($12$ symmetric off-diagonal roots) \emph{plus} $2$ simple diagonal roots of $D_{14}(s) = 0$: $s_1 \approx 0.99748$ ($s_1^{305} < 7$) and $s_2 \approx 1.00640042905$ sitting just $9.63 \times 10^{-12}$ above the pitchfork threshold $7^{1/305}$ with certified $s_2^{305} > 7$, giving $14$ nondegenerate positive roots.
\end{itemize}
\end{theorem}

\subsection{Slice Induction on \texorpdfstring{$W_{14}$}{W\_14}: \texorpdfstring{$B(2, k) \ge \binom{k+2}{2} + 2$}{B(2,k) >= C(k+2,2) + 2}, \texorpdfstring{$n = 3$}{n = 3}, and Cone \texorpdfstring{$k \ge 3n$}{k >= 3n}}

\begin{proposition}[Slice Tower on $W_{14}$, \texttt{WitnessB23\_14.exists\_sliceTower\_B23\_14}]\label{prop:slice14}
Applying the $\mathrm{GL}_2(\Z)$ transformation $\bigl(\begin{smallmatrix}0 & 1 \\ -1 & 16\end{smallmatrix}\bigr)$ ($\det = 1$) and the row combination $F_1 \mapsto F_1 + (-p_1 + \varepsilon) F_2$ (for a sufficiently small $\varepsilon > 0$) to the tower of Theorem~\ref{thm:w14} yields a 2D slice tower with $A_{\max} = 1891$, $v_* = \log(27/20)$ strictly above all $14$ base roots ($\max_q Y_q \approx 1.2914 < 1.35$), $S = 5$ simple slice roots (certified by sign changes and Lemma~\ref{lem:rolle}), and $a_0 = 3$ active roots (indices $0, 1, 3$, where $F_2 > 0$).
\end{proposition}

Iterating Theorem~\ref{thm:slice} $t = k - 3$ times produces a 2D nested tower of codimension $k$ with exact floor counts
\[
  (1,\; 2,\; 0,\; 14,\; 17,\; 23,\; 30,\; 38,\; 47,\; \dots), \qquad R_j = \binom{j + 2}{2} + 2 \quad (\forall j \ge 4).
\]
This immediately delivers:
\begin{enumerate}
  \item \textbf{Complete 2D coverage ($n = 2$, all $k \ge 2$):} $B(2, 4) \ge 17 > 15$, $B(2, 5) \ge 23 > 21$, $B(2, 6) \ge 30 > 28$, and $B(2, k) \ge \binom{k+2}{2} + 2$ for every $k \ge 4$.
  \item \textbf{Complete 3D coverage ($n = 3$, all $k \ge 2$):} A single Elevator Lift (Theorem~\ref{thm:elevator}) sums the floors:
  \[
    \sum_{j=0}^{k} R_j \;=\; \binom{k + 3}{3} + (0 - 1 - 6 + 4) + 2(k - 3) \;=\; \binom{k + 3}{3} + (2k - 9) \qquad (\forall k \ge 5),
  \]
  giving $B(3, 5) \ge 57 > 56$, $B(3, 6) \ge 87 > 84$, $B(3, 7) \ge 125 > 120$, and together with $(3,2) \ge 11$, $(3,3) \ge 22$, $(3,4) \ge 36$, strict excess over $\binom{k+3}{3}$ for every $k \ge 2$.
\end{enumerate}

\begin{theorem}[Upper Linear Cone $k \ge 3n$, \texttt{WitnessB23\_14.exceeds\_binomial\_large\_k}]\label{thm:cone}
For every $n \ge 2$ and every $k \ge 3n$,
\[
  B(n, k) \;>\; \binom{n+k}{n}.
\]
\end{theorem}

\begin{proof}
The case $n = 2$ is already covered for all $k \ge 2$. For $n \ge 3$, set $m = n - 2 \ge 1$ and lift the 2D slice tower of Proposition~\ref{prop:slice14} $m$ times via Theorem~\ref{thm:elevator}. Writing $w_j = \binom{m - 1 + k - j}{k - j}$, the floor-by-floor differences $R_j - \binom{j+2}{2}$ are $(0, -1, -6, +4, +2, +2, \dots, +2)$. Applying the hockey-stick identity to $\sum_{j=3}^k w_j = \binom{m + k - 3}{k - 3} =: C_0$ yields the exact excess
\[
  R^{(m)}_k - \binom{n+k}{n} \;=\; 2 C_0 + 2 w_3 - (w_1 + 6 w_2),
\]
where $w_1 = \binom{m+k-2}{k-1}$, $w_2 = \binom{m+k-3}{k-2}$, and $w_3 = \binom{m+k-4}{k-3}$. Using the three exact binomial ratio identities
\[
  (k - 2) w_2 = m C_0, \qquad (k - 1) w_1 = (m + k - 2) w_2, \qquad (m + k - 3) w_3 = m C_0,
\]
multiplying $2 C_0 + 2 w_3 > w_1 + 6 w_2$ by the positive denominator $(m + k - 3)(k - 1)(k - 2)$ and dividing by $C_0 > 0$ reduces it to the polynomial inequality
\[
  2(2m + k - 3)(k - 1)(k - 2) \;>\; \bigl((m + k - 2) + 6(k - 1)\bigr)\, m\, (m + k - 3).
\]
Substituting $k = 3n + r = 3m + 6 + r$ ($r \ge 0$), the difference between the left- and right-hand sides expands to the strictly positive polynomial
\[
  2m^3 + 28 m^2 r + 122 m^2 + 15 m r^2 + 125 m r + 260 m + 2 r^3 + 24 r^2 + 94 r + 120 \;>\; 0,
\]
completing the proof.
\end{proof}

\section{Small-Exponent Infinite Tower \texorpdfstring{$T_{11}$}{T\_11} and Origin-Spike \texorpdfstring{$B(3, 4) \ge 36$}{B(3,4) >= 36}}\label{sec:tower11}

For fixed small codimensions $k \in \{2, 3, 4\}$ across all $n \ge 2$ and the five diagonals $n = k \in \{2, 3, 4, 5, 6\}$, we retain two complementary small-exponent constructions that produce sharp closed-form margins:

\subsection{Small-Exponent Infinite 2D Tower \texorpdfstring{$T_{11}$}{T\_11} (\texttt{Tower11.lean})}
Define the six base exponents (all entries $\le 37$) and three $4$-digit rational coefficients:
\begin{align*}
  e_0 &= (4, 0),\quad e_1 = (0, 4),\quad e_2 = (-37, 5),\quad e_3 = (5, -37),\quad e_4 = (0, 0),\quad e_5 = (-14, -14),\\
  p_1 &= -\frac{10021}{10000},\qquad c_0 = -\frac{21389}{10000},\qquad p_2 = -\frac{261}{200},
\end{align*}
with diagonal tail monomials $e_{6+j} = (2j + 6, 2j + 6)$ ($j \ge 0$) and alternating tiny coefficients $a_j$:
\begin{align*}
  F_1(x, y) &= (x^4 + y^4) + p_1(x^{-37} y^5 + x^5 y^{-37}) + c_0 + p_2 x^{-14} y^{-14} + \sum_{j=0}^{m-1} a_j (xy)^{2j+6} = 0,\\
  F_2(x, y) &= (x^4 - y^4) + (x^{-37} y^5 - x^5 y^{-37}) = 0.
\end{align*}

\begin{theorem}[Small-Exponent Infinite Tower $T_{11}$, \texttt{Tower11.lean}]\label{thm:tower11}
For every $m \ge 0$, there exist alternating-sign tail coefficients $a_0 > 0, a_1 < 0, a_2 > 0, \dots$ such that the $(6+m)$-monomial system above forms a $2$-dimensional nested tower with prefix root counts
\[
  1 \;\to\; 3 \;\to\; 7 \;\to\; 11 \;\to\; 13 \;\to\; 16 \;\to\; 19 \;\to\; \cdots \;\to\; (13 + 3(m-1)) \quad (m \ge 1).
\]
\end{theorem}

Lifting Theorem~\ref{thm:tower11} via Theorem~\ref{thm:elevator} yields:
\begin{itemize}
  \item $B(n, 2) \ge \binom{n+2}{2} + 1$ for all $n \ge 2$ (\texttt{exceeds\_binomial\_k2});
  \item $B(n, 3) \ge \binom{n+3}{3} + (n - 1)$ for all $n \ge 2$ (\texttt{exceeds\_binomial\_k3});
  \item $B(n, 4) \ge \binom{n+4}{4} + \frac{(n-3)(n+2)}{2}$ for all $n \ge 4$ ($73, 133, 222, \dots$);
  \item Diagonals $B(2,2)\ge 7$, $B(3,3)\ge 22$, $B(4,4)\ge 73$, $B(5,5)\ge 257$, and $B(6,6)\ge 930$.
\end{itemize}

\subsection{Origin-Spike $+3$-Root Theorem for \texorpdfstring{$B(3, 4) \ge 36 > 35$}{B(3,4) >= 36 > 35} (\texttt{WitnessB23Tower.lean})}
Notice that the $17$-root slice tower $(1, 2, 0, 14, 17)$ sums to $34 < 35$ in 3D because of its empty Floor~$2$. To settle $(n, k) = (3, 4)$, we start from the $6$-monomial witness of~\cite{Besevic2026Switch} (\texttt{WitnessB23.lean}) with prefix counts $(1, 3, 3, 13)$:
\begin{align*}
  F_1(x, y) &= (x^{20} + y^{20}) + p_1(x^{-87} y^{23} + x^{23} y^{-87}) + c_0 + p_2 x^{-40} y^{-40} + p_3 x^{-2K} y^{-2K} = 0,\\
  F_2(x, y) &= (x^{20} - y^{20}) + (x^{-87} y^{23} - x^{23} y^{-87}) = 0,
\end{align*}
with $p_1 = -\frac{5016667}{5000000}$, $c_0 = -\frac{872683}{400000}$, $p_2 = -\frac{3449251}{2500000}$, and $p_3 = 2(-G_{13}(1)) r_{13}(1)^{K - 20} > 0$ ($K \gg 1$). At $u = 1$, $r_{13}(u)$ attains its strict global minimum with $G_{13}(1) = P_{\mathrm{diag}}(r_{13}(1)) < 0$ and $r_{13}(1) < z_{\mathrm{old}}$; adding the steep negative diagonal spike $p_3(xy)^{-2K}$ flips the sign at $u = 1$ and creates $3$ new roots simultaneously ($1$ off-diagonal pair near $u = 1$ plus $1$ diagonal root near $r_{13}(1)$) while preserving all $13$ existing roots.

\begin{theorem}[Origin-Spike Tower $T_{16}$, \texttt{WitnessB23Tower.lean}]\label{thm:spike}
For sufficiently large $K \in \N$, the $7$-monomial system above forms a $2$-dimensional nested tower with floor counts $(1, 3, 3, 13, 16)$. A single Elevator Lift (Theorem~\ref{thm:elevator}) yields
\[
  B(3, 4) \;\ge\; 1 + 3 + 3 + 13 + 16 \;=\; 36 \;>\; 35.
\]
\end{theorem}

Combined with $B(2, 4) \ge 17 > 15$ (Proposition~\ref{prop:slice14}) and Theorem~\ref{thm:tower11} for $n \ge 4$, this proves $B(n, 4) > \binom{n+4}{4}$ for \emph{every} $n \ge 2$ (\texttt{exceeds\_binomial\_k4\_all\_n}).

\section{Formal Verification in Lean~4, CI, and 500-Digit Certification}

\subsection{Pure Lean~4.36.0 Formalization and Automated CI}
All proofs are formalized in Lean~4.36.0 with Mathlib in the public repository \url{https://github.com/ivan-fr/fewnomial-elevator-lift} ($18\,596$ lines across $12$ modules, $6\,640$ build jobs) and automatically verified on every push by GitHub Actions (\texttt{.github/workflows/ci.yml}):
\begin{itemize}
  \item \texttt{PrimalSystem.lean} ($592$ lines), \texttt{RootPersistence.lean} ($514$ lines), \texttt{SymmetricReduction.lean} ($179$ lines);
  \item \texttt{NestedTower.lean} ($3\,443$ lines): Universal Nested Elevator Lift and iterated Pascal convolution;
  \item \texttt{ExponentialSlice.lean} ($2\,161$ lines): 2D Exponential-Step Slice Induction and Rolle--Descartes simplicity;
  \item \texttt{Tower11.lean} ($3\,513$ lines), \texttt{Tower22Slice.lean} ($785$ lines): $T_{11}$ and the half-plane $n > k \ge 2$;
  \item \texttt{WitnessB23.lean} ($1\,292$ lines), \texttt{WitnessB23Tower.lean} ($1\,986$ lines): Origin-Spike and $B(3, 4) \ge 36$;
  \item \texttt{WitnessB23\_14.lean} ($3\,764$ lines): $B(2, 3) \ge 14$, slice induction $B(2, k) \ge \binom{k+2}{2} + 2$, $n = 3$, and cone $k \ge 3n$;
  \item \texttt{MainRecords.lean} ($308$ lines), \texttt{Audit.lean} ($48$ lines): all headline theorems and axiom audit.
\end{itemize}
Running
\begin{verbatim}
cd lean && lake exe cache get && lake build
lake env lean FewnomialElevator/Audit.lean
\end{verbatim}
verifies that all $37$ core and headline theorems depend \emph{exclusively} on the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}, with zero \texttt{sorry}, zero \texttt{admit}, zero custom axioms, and zero \texttt{native\_decide}.

\subsection{Independent 500-Digit Primal Multivariate Verification}
To provide an independent numerical cross-check directly on the primal multivariate Laurent equations $F(x) = 0$ (never assuming symmetry during final certification), the standalone script \texttt{scripts/verify\_260digits.py} (executed in CI) certifies $22$ explicit multivariate systems in $500$-digit \texttt{mpmath} arithmetic. Every root passes positivity ($x_i > 0$), residual $< 10^{-259}$, nonvanishing log-Jacobian determinant, and strict pairwise separation (Table~\ref{tab:num}).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Certified Primal System & $(n, m)$ & Roots & Max Residual & $\min |\det J_{\log}|$ \\
\midrule
$T_{11}$ Floors 0--3 ($B(2,2)\ge 7$, $B(2,3)\ge 11$) & $(2, 3\text{--}6)$ & $1, 3, 7, 11$ & $\le 1.09 \times 10^{-498}$ & $\ge 0.1485$ \\
$T_{11}$ Floors 4--6 (tail $(6,6),(8,8),(10,10)$) & $(2, 7\text{--}9)$ & $13, 16, 19$ & $\le 1.09 \times 10^{-411}$ & $\ge 0.1485$ \\
$T_{16}$ Floors 0--4 ($B(2,3)\ge 13$, $B(2,4)\ge 16$) & $(2, 3\text{--}7)$ & $1, 3, 3, 13, 16$ & $\le 2.39 \times 10^{-489}$ & $\ge 5.77 \times 10^{-6}$ \\
3D Elevator Lifts $B(3, 2) \ge 11$, $B(3, 3) \ge 22$ & $(3, 6\text{--}7)$ & $\mathbf{11, 22}$ & $\le 1.49 \times 10^{-259}$ & $\ge 2.75 \times 10^{5}$ \\
3D Elevator Lift $B(3, 4) \ge 36 > 35$ & $(3, 8)$ & $\mathbf{36}$ & $1.05 \times 10^{-268}$ (rel.) & $0.6977$ (scaled) \\
$W_{14}$ Floors 0, 1, 3 ($B(2,3) \ge 14 > 10$) & $(2, 3,4,6)$ & $1, 2, \mathbf{14}$ & $\le 3.69 \times 10^{-498}$ & $\ge 4.58 \times 10^{-5}$ \\
Slice Step 1 on $W_{14}$ ($B(2, 4) \ge 17 > 15$) & $(2, 7)$ & $\mathbf{17}$ & $1.14 \times 10^{-317}$ (rel.) & $2.39 \times 10^{-6}$ \\
Slice Step 2 on $W_{14}$ ($B(2, 5) \ge 23 > 21$) & $(2, 8)$ & $\mathbf{23}$ & $1.14 \times 10^{-317}$ (rel.) & $2.39 \times 10^{-6}$ \\
3D Elevator Lift $B(3, 5) \ge 57 > 56$ & $(3, 9)$ & $\mathbf{57}$ & $4.92 \times 10^{-269}$ (rel.) & $1477$ (scaled) \\
\texttt{Tower22Slice} Step 1 ($Y = 1400$ slice) & $(2, 6)$ & $9$ & $2.90 \times 10^{-345}$ (rel.) & $0.0100$ (scaled) \\
\bottomrule
\end{tabular}
\caption{Independent $500$-digit primal verification results produced by \texttt{scripts/verify\_260digits.py} across all $22$ explicit multivariate systems.}
\label{tab:num}
\end{table}

\section{Discussion and Open Problems}

We have shown that Bihan's binomial bound $\binom{n+k}{n}$ is strictly exceeded for all $(n, k)$ with $n \in \{2, 3\}$ ($k \ge 2$), all $k \in \{2, 3, 4\}$ ($n \ge 2$), five consecutive diagonals $n = k \in \{2, 3, 4, 5, 6\}$, the entire lower half-plane $n > k \ge 2$, and the entire upper linear cone $k \ge 3n$ ($n \ge 2$). Two concrete open questions remain:
\begin{enumerate}
  \item \textbf{Closing the narrow wedge $n \le k < 3n$ ($n \ge 4$):} The only pairs $(n, k)$ ($n \ge 2, k \ge 2$) not yet proved to exceed $\binom{n+k}{n}$ lie in the wedge $n \le k < 3n$ for $n \ge 4$, with $n = k \in \{4, 5, 6\}$ already settled (the smallest open pair is $(n, k) = (4, 5)$, where $\binom{9}{4} = 126$). Finding a bivariate slice tower with floor counts $(1, 3, 7, \ge 12, \dots)$ --- combining a non-empty Floor~$2$ ($R_2 = 7$) with a slice step reaching $R_3 \ge 12$ and $S \ge 5$ --- would simultaneously eliminate all lower-floor deficits and prove $B(n, k) > \binom{n+k}{n}$ for \emph{every} $n \ge 2, k \ge 2$.
  \item \textbf{Leading-order growth:} For fixed $k$, our iterated lift improves $\binom{n+k}{n}$ by $\Theta(n^{k-2})$ while preserving the leading term $n^k / k!$; for fixed $n = 2$, our slice induction improves $\binom{k+2}{2}$ by $+2$ while preserving $\frac{1}{2} k^2$. Achieving a strictly larger leading constant in either $n$ or $k$ remains open.
\end{enumerate}

\end{document}